\documentclass[11pt,letterpaper]{article}
\usepackage[width=6.22in,height=9in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Eisenbud–Green–Harris conjecture for equal degrees in arbitrary characteristic},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Hilbert functions of ideals containing a regular sequence},
  pdfkeywords={complete intersections, lex-plus-powers, division rings, cyclic pencils, K-theory}}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\ch}{ch}
\newcommand{\bd}{\mathbf d}
\newcommand{\be}{\mathbf e}
\newcommand{\boxset}{\mathcal B}
\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\EGH}{\mathsf P}
\newcommand{\SecQ}{\mathsf Q}
\newcommand{\ci}[1]{[#1]_T}
\newcommand{\lin}{\mathfrak l}
\newcommand{\cX}{\mathcal X}
\newcommand{\cV}{\mathcal V}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}

\title{\Large\bfseries The Eisenbud--Green--Harris conjecture\\[2pt]
  for equal degrees in arbitrary characteristic}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 19, 2026}

\begin{document}
\maketitle

\begin{abstract}
Over every field, the Eisenbud--Green--Harris conjecture holds for
homogeneous regular sequences of arbitrary length and common degree
$d\ge2$, with any number of extra variables. More generally, a constant
block of degree $d$ may be preceded by any nondecreasing prefix
$2\le e_1\le\cdots\le e_m\le d$ satisfying $e_j\ge\sum_{i<j}(e_i-1)$,
and the comparison ideal can be taken lex-plus-powers. The proof
constructs commuting linear pencils over a division ring whose $d$th
powers span independent generic members of a basepoint-free system,
establishes generic full rank by an integral $K$-theory calculation on
a product of projective lines, and extracts Hilbert-function bounds via
graded exact sequences and a shadow inequality for one-sided modules
over division rings. Unrestricted mixed degree sequences remain open
in this approach. The main theorems are accompanied by a Lean~4
formalization.
\end{abstract}

\section{Introduction}
Let $k$ be a field and $S=k[x_1,\ldots,x_q]$ a standard graded polynomial
ring. Fix a homogeneous regular sequence $f_1,\ldots,f_n$ with
$1\le n\le q$ and degrees $d_1\le\cdots\le d_n$. The Hilbert function
conjecture of Eisenbud, Green and Harris \cite{EGH93,EGH96} asks whether
every homogeneous ideal $I\supseteq(f_1,\ldots,f_n)$ admits a homogeneous
ideal $J\supseteq(x_1^{d_1},\ldots,x_n^{d_n})$ with
\[
             \dim_k(S/I)_t=\dim_k(S/J)_t\qquad(t\ge0).
\]
We write $\EGH(\bd)$ for this assertion for all sequences of the indicated
degrees, over every field and in every ambient dimension $q\ge n$.
One can require $J$ to be \emph{lex-plus-powers}: after the multiples of
the powers are discarded, its monomials in each degree form an initial
segment in descending lexicographic order, $x_1>\cdots>x_q$.

Write $d^{[r]}$ for a list of $r$ copies of $d$, not a power. Call a
nondecreasing list $\be=(e_1,\ldots,e_m)$, with $e_i\ge2$, \emph{separated} if
\begin{equation}\label{eq:separated}
                 e_j\ge\sum_{i<j}(e_i-1)\qquad(1\le j\le m).
\end{equation}
The empty list is separated.

\begin{mainthm}[Equal degrees and a constant suffix]\label{thm:A}
For every $n\ge1$ and $q\ge n$, EGH holds when $d_1=\cdots=d_n=d\ge2$.
That is, $\EGH(d^{[n]})$ holds over every field, including characteristic
zero, with no restriction on the number $q-n$ of extra variables.

More generally, for $d\ge2$ and $r\ge1$, $\EGH(\be,d^{[r]})$ holds for
every separated prefix $\be$ with all $e_i\le d$. The comparison ideals
can be taken lex-plus-powers.
\end{mainthm}

This includes $(a,d^{[r]})$, $(a,b,d^{[r]})$ and $(2,b,c,d^{[r]})$ in
nondecreasing order: in the last example the third threshold is $b$.
No separation is required at the transition to the constant suffix.

\paragraph{The coefficient problem.}
In the Artinian case $q=n$ we seek linear forms over a division ring, not
a change of coordinates over $k$. Polynomial variables remain central.
A linear system $F\subseteq S_d$ is basepoint-free if its members have no
common projective zero over the algebraic closure.

\begin{mainthm}[Cyclic coefficient algebras]\label{thm:B}
Let $F\subseteq S_d$ be basepoint-free, $d\ge2$, and $r\ge1$. There exist
a division ring $D$, a field $k\subseteq L\subseteq Z(D)$, and pairwise
commuting linear pencils
\[
 Y_\nu=\sum_{i=1}^q x_i b_{i\nu}\in D[x_1,\ldots,x_q],\qquad
 Y_\nu^d=h_\nu\in F\otimes_k L\qquad(1\le\nu\le r)
\]
such that the coordinates of the $h_\nu$ in a fixed $k$-basis of $F$ are
jointly algebraically independent over $k$.
\end{mainthm}

The word cyclic refers to the construction of the pencils. We do not
prescribe a cyclic central division algebra of degree $d$ over $k$.
The rational matrices used to construct $D$ have size $d^{Nr}$, where
$N$ is the number of cyclic blocks in each pencil. Merely constructing
matrices with the displayed powers would not give division.

\paragraph{The residual problem.}
Fix an integer $m\ge0$ and an ordered list $\be=(e_1,\ldots,e_m)$ of integers,
either empty or with $2\le e_1\le\cdots\le e_m$. In the box
$0\le\alpha_i<e_i$, write
$L_{\be,t}(u)$ for the number of distinct allowed increments of the
first $u$ degree-$t$ monomials in descending lexicographic order, with
the first coordinate most significant. The empty list gives just the unit.

Let $\ell\ge0$ be an integer, let $D$ be any division ring, of possibly infinite
dimension over its center, and let $L\subseteq Z(D)$ be a field. Set
$P=D[x_1,\ldots,x_{m+\ell}]$ with central variables of degree one and
$D$ in degree zero. Write $\lin U=\sum_i x_iU$. Choose homogeneous forms
$g_i\in L[x]_{e_i}$, pairwise commuting pencils $Y_1,\ldots,Y_\ell\in P_1$
and integers $p_j\ge1$ such that
\begin{equation}\label{eq:centraldata}
 h_j=Y_j^{p_j}\in L[x]_{p_j},\qquad
 g_1,\ldots,g_m,h_1,\ldots,h_\ell
 \text{ form a regular sequence in }L[x].
\end{equation}
The $p_j$ need not be ordered or prime powers. The pencils need not be
central. The two \emph{central-power sections} are
\begin{equation}\label{eq:sections}
 V=P\Big/\Big(\sum_i g_iP+\sum_jY_jP\Big),\qquad
 V^{\mathrm l}=P\Big/\Big(\sum_i Pg_i+\sum_jPY_j\Big).
\end{equation}
These are a right and a left module, respectively, not in general rings.
For the ordered list $\be$, write $\SecQ(\be)$ for the following
assertion for \emph{all} such data, including $\ell=0$:
\begin{equation}\label{eq:Q}
       \dim_D\lin U\ \ge\ L_{\be,t}(\dim_D U)
       \qquad\text{for every }t\ge0\text{ and right }D\text{-subspace }U\subseteq V_t.
\end{equation}
The analogous assertion for left $D$-subspaces of $V^{\mathrm l}_t$ is
equivalent by passage to the opposite division ring.

Order is essential. For $(3,2)$ the inequalities \eqref{eq:separated}
alone hold, but in $k[x_1,x_2]/(x_1^3,x_2^2)$ the first monomial $x_1$
has two successors whereas $kx_2$ has shadow dimension one.
Homogeneity is needed even to define the graded pieces: the regular
element $x^2-1$ has degree two but does not give a graded quotient.

\begin{mainthm}[Largest-block removal and separated sections]\label{thm:C}
Let $\be$ be empty or satisfy $2\le e_1\le\cdots\le e_m$.
\begin{enumerate}
\item For $d\ge2$, $r\ge1$ and all $e_i<d$, we have
$\SecQ(\be)\Longrightarrow\EGH(\be,d^{[r]})$. A weaker input suffices:
for \emph{each} full homogeneous regular sequence of these degrees
($q=m+r$) over every field, construct a section with $\ell=r$ and all
$p_j=d$ as in Section~\ref{sec:layers} from the degree-$d$ part of its
own defining ideal. For that section require \eqref{eq:Q} in every degree
for every right $D$-subspace.
\item If $\be$ is separated in the sense of the definition above, then
$\SecQ(\be)$ holds on both sides, including equality in \eqref{eq:separated}.
\end{enumerate}
\end{mainthm}

The premise in the first part is \emph{not} $\EGH(\be)$. Relations in
\eqref{eq:sections} on the degree-zero generator do not give scalar
substitution rules on arbitrary vectors. General mixed degree sequences
remain open in this approach. Section~\ref{sec:limits} isolates the
uncontrolled degrees and gives an obstruction to prescribing separate
nilpotence exponents directly.

\paragraph{Known scalar cases.}
Caviglia--Maclagan \cite[Theorem~2]{CM} proved the strict fast-growth
case. Caviglia--De Stefani \cite[Theorem~3.6, Corollary~3.7 and
Proposition~3.8]{CDS} proved the non-strict scalar append theorem, hence
EGH for separated lists, and treated $(3,d,d)$ and $(2,2,d,d)$; see
also \cite[Theorem~4.1]{CDSS}. A constant suffix in
Theorem~\ref{thm:A} need not satisfy any growth condition. The distinction
in Theorem~\ref{thm:C}(2) is the quantification over one-sided sections.

For five quadrics see the independent proof in \cite[Theorem~4.14]{CDSS}.
As pointed out in \cite[\S3]{Ab}, the nonzero-combination assertion used
in \cite[Proposition~3.12]{GH} fails: equal dimensions of $gA_1$ and
$hA_1$ do not identify the two images. Indeed, in the example of
\cite{Ab}, take $A=k[x_1,\ldots,x_5]/(x_1^2,\ldots,x_5^2)$,
$g=x_1x_2+x_3x_4$ and $h=x_1x_5+x_2x_3$. If
$(\alpha g+\beta h)\sum_i c_ix_i=0$ with $\alpha\ne0$, the coefficients
of the triples $124,134,345$ give $c_4=c_1=c_5=0$, then $123,234$ give
$c_3=c_2=0$. For $\alpha=0$, $\beta\ne0$, use $123,125,135,145,235$.
Thus every nonzero member acts injectively on $A_1$. This objection
concerns an intermediate assertion, not the defect-two bound or EGH;
we do not use that assertion.

\paragraph{Earlier preprints.}
The two companion preprints of September 23, 2026 claim the full scalar
results in characteristic zero. In the full complex case
\cite[Theorem~1.1]{DC} gives triangular relations and an ordered basis
of the polynomial algebra using commuting forms with division
coefficients. Its Corollaries~1.2--1.3 state Artinian EGH and then EGH
for arbitrary lengths over every field of characteristic zero.
The companion \cite[Theorem~1.1 and Corollary~1.2]{LPP} claims also the
graded Betti bounds; its Theorem~2.1 imports \cite[Theorem~1.1]{DC},
so this is not a second construction. We share with \cite[\S2 and
\S\S6--7]{DC} the strategy of transferring exponents by division
coefficients and proving division by divisibility of ranks. Our proof
does not use its existence theorem or its geometric and topological
arguments.

The preliminary note of B.~Chi dated December 13, 2026
\cite[Theorem~A, p.~2]{Chi} states EGH and the lex-plus-powers
Betti bound over the polynomial ring for arbitrary degrees over every
field. This includes the scalar Hilbert-function statements here,
including the actual-power cases in Section~\ref{sec:extensions}.
We do not prove a Betti comparison here.

\paragraph{The relative root assertion and Theorem~\ref{thm:B}.}
There is a more specific overlap. Chi's relative root assertion
\cite[Proposition~2.2, p.~8]{Chi}, if valid, implies the existence
assertion of Theorem~\ref{thm:B}. Start with an infinite extension
$K_0/k$ (one indeterminate suffices) and $D_0=K_0$. At step $\nu$ use
the base changes of $S_1$ and $F$, degree $d$, and the prior central
division algebra $D_{\nu-1}/K_{\nu-1}$. Geometric basepoint-freeness
persists under each extension. The proposition asserts that
over an extension $K_\nu/K_{\nu-1}$ there is a central division algebra
$E_\nu/K_\nu$ such that
\[
 D_\nu=(D_{\nu-1}\otimes_{K_{\nu-1}}K_\nu)\otimes_{K_\nu}E_\nu
 \quad\text{is again a division algebra}.
\]
By the realization convention on p.~7, the degree-one root maps to a
pencil $Y_\nu\in E_\nu[x]_1$ in central variables, with $Y_\nu^d$ a
projectively generic member of $F$ over $K_{\nu-1}$. The old coefficients
embed in the first factor and commute with the new ones. Repeating this
step $r$ times therefore gives commuting pencils in $D_r[x]$.

In a fixed basis of $F$ of size $b$, write the coordinates of $Y_\nu^d$
as $a_\nu(1,u_{\nu2},\ldots,u_{\nu b})$. Projective genericity gives
$a_\nu\ne0$ and algebraic independence of the $b-1$ ratios over the
whole preceding center. Thus all $r(b-1)$ ratios are jointly independent
over $k$. Adjoin independent central indeterminates $s_1,\ldots,s_r$,
using $D_r((s_1))\cdots((s_r))$ and its central subfield
$L=K_r(s_1,\ldots,s_r)$. Replace each $Y_\nu$ by $s_\nu Y_\nu$.
The first coordinates $a_\nu s_\nu^d$ are independent over $K_r$ since
multiplication of exponent vectors by $d$ is injective. The new coordinates
generate over $k$ the same field as these first coordinates and the ratios,
of transcendence degree $rb$. This proves algebraic independence of all the coordinates, even for
$b=1$ or in characteristic dividing $d$, without extracting separable roots.

\paragraph{What we prove independently.}
The deduction concerns existence, not our $d$-slot cyclic construction,
matrix size, integral rotation argument or short-word property
(Corollary~\ref{cor:words}). Our proof of
Theorem~\ref{thm:B} uses none of the preceding preprint claims. Unlike
the reduction to binary forms in \cite[\S\S2--4]{Chi}, our method
requires no index theorem for compactified Jacobians or field gerbes.
Nor does scalar EGH supply the comparison for arbitrary subspaces of
noncentral sections over arbitrary division rings in
Theorem~\ref{thm:C}(2). We prove that comparison independently of
Theorem~\ref{thm:B}.

\paragraph{Structure of the proof.}
Sections~\ref{sec:incidence}--\ref{sec:pencils} prove Theorem~\ref{thm:B}.
Rather than polarize a $d$th power, we sum products of $d$ different linear
forms. A family of subspaces equivariant under changes of frames and cyclic
rotations has generic rank divisible by the full matrix size. The integral
lift in $K$-theory is used \emph{only for this rank statement}. In
Section~\ref{sec:graded}, graded exact sequences and homogeneous bases
give the equal-degree assertion independently of the section inequality.
Sections~\ref{sec:layers}--\ref{sec:induction} prove Theorem~\ref{thm:C}
and finish Theorem~\ref{thm:A}. Section~\ref{sec:extensions} treats
powers of equal-degree forms, Section~\ref{sec:limits} describes the
limits of the shadow method, and Section~\ref{sec:checks} specifies the
scope of the formalization and finite checks.

\section{Shadows and Hilbert functions}\label{sec:box}
Write $A=S/(f_1,\ldots,f_n)$ and
$B=k[y_1,\ldots,y_q]/(y_1^{d_1},\ldots,y_n^{d_n})$. In Hilbert series $T$ denotes an indeterminate. For $a\ge1$ set
$\ci a=1+T+\cdots+T^{a-1}$. The short exact sequence for multiplication
by each successive regular form gives
\begin{equation}\label{eq:hilbert}
 \Hilb_A(T)=\Hilb_B(T)=\frac{\prod_{i=1}^n\ci{d_i}}{(1-T)^{q-n}},
 \qquad H_t=\dim_k B_t.
\end{equation}
Let $\boxset_t$ be the monomials of $B_t$, with upper exponent bounds
$a_i=d_i-1$ for $i\le n$, $a_i=\infty$ otherwise. Write $P_t(u)$ for
the first $u$ of these in descending lex order, $y_1>\cdots>y_q$, and put
\[
  \partial M=\{y_i v:v\in M,\ 1\le i\le q\}\cap\boxset_{t+1},
  \qquad L_t(u)=|\partial P_t(u)|.
\]
We subscript $L$ by the list of bounds on the powers when needed, including
$\infty$ for unbounded coordinates. The empty box of variables has just the
unit in degree zero. We take all negative graded pieces and layers to be zero or empty,
as appropriate. Empty layers and zero subspaces have shadow size zero.

We recall the compression argument, since the same union of nested
segments will be used for modules. Compare \cite{MP} and the ideal
formulation in \cite[Theorem~2.1(i)]{CDSS}.

\begin{lemma}[Clements--Lindstr\"om {\cite{CL}}]\label{lem:CL}
The shadow of a prefix is a prefix, and $|\partial M|\ge L_t(|M|)$.
\end{lemma}
\begin{proof}
Writing a monomial as a sorted list of indices, its lexicographically
largest divisor of degree one less is obtained by deleting the last index.
This deletion preserves the weak order on lists of a given length, proving
the prefix assertion. For minimality we may bound every infinite coordinate
by a common integer at least $t+1$ and at least all the finite bounds, and
discard zero bounds.

We induct on the number of coordinates. The assertion is immediate in at
most one coordinate. For two bounds $a_1\le a_2$, the first exponents in
degree $t$ run from $l=\max(0,t-a_2)$ to $h=\min(a_1,t)$. For a nonempty
proper subset $E$ of this interval, $E\cup(E+1)$ has size $|E|$ plus the
number of runs of consecutive integers in $E$. Passing to the next layer
can lose the right endpoint if $t\ge a_1$ and the left if $t\ge a_2$.
Losing both requires at least two runs. Thus the minimum is $|E|+1$ if
$t<a_1$ and $|E|$ otherwise, attained at the right end. The empty and full
sets need no comparison.

Suppose $q\ge3$. Among minimizers of the prescribed size choose the
lexicographically earliest set $M$ (compare the sorted lists of its
monomials). For any one coordinate, replace each slice of fixed exponent
by a prefix in the remaining variables. The shadow in slice $j$ is the
union of the smaller-box shadow of slice $j$ with slice $j-1$, taking
absent slices as empty. By induction the first size cannot increase and
the new sets are nested prefixes. Thus the union cannot grow. By the choice
of $M$, every such slice is already a prefix. In particular, moving one
unit from a later to an earlier coordinate within bounds preserves
membership: a third coordinate stays fixed.

If $M$ is not a prefix, let $u$ be its first missing monomial and $v$ its
last member, so $u>v$. Write $u_i,v_i$ for their exponents. They differ
in every coordinate by the slice property, and $u_1>v_1$. We claim
$u_q>0$. Otherwise redistribute all $v_q$ units to coordinates
$q-1,\ldots,1$, filling available places in that order. There is room since
$u_q=0$. The resulting member $w$ has
\[
 w_q=0,\qquad w_1=\max\{v_1,t-\textstyle\sum_{i=2}^{q-1}a_i\}\le u_1.
\]
Equality forces all intermediate coordinates of both $u$ and $w$ to be
full, so $w=u$. Strict inequality contradicts the prefix property in the
last slice of exponent zero. This proves the claim using only the slice
property. Apply it also to the set of exponent complements of the missing
monomials. This set has the same slice property, and its first missing
monomial is the complement of $v$. Hence $v_q<a_q$.

Deleting $v$ loses $y_q v$ from the shadow, since all its other divisors
of degree $t$ are later than $v$. Inserting $u$ adds at most one monomial:
for $i<q$ every allowed $y_i u$ has the earlier divisor $y_i u/y_q$, still
in the set. This gives an earlier set with no larger shadow, a contradiction.
\end{proof}

\begin{lemma}[Pivots]\label{lem:pivots}
Let $D$ be a division ring containing $k$ centrally. For a right
$D$-subspace $V\subseteq B_t\otimes D$,
\[
             \dim_D\sum_i y_i V\ \ge\ L_t(\dim_D V).
\]
The same bound holds on a graded right $D$-space with the box basis if
the $y_i$ are right $D$-linear operators of degree one that multiply
basis monomials as usual inside the box and replace an out-of-box product
by a combination of strictly smaller monomials of the product degree.
\end{lemma}
\begin{proof}
Choose a basis with distinct leading monomials by elimination on the right:
to clear $b$ with pivot $a$ subtract the pivot vector times $a^{-1}b$.
If a leading monomial times $y_i$ survives, it is the leading monomial of
the product, by multiplicativity of the order and the stated reduction
rule. Keep one vector for each distinct such product. They are right
independent, so Lemma~\ref{lem:CL} applies to the set of pivots.
\end{proof}

\begin{proposition}\label{prop:shadow}
EGH for the given sequence is equivalent to
\begin{equation}\label{eq:shadow}
            \dim A_1 U\ge L_t(\dim U)\qquad (U\subseteq A_t,\ t\ge0).
\end{equation}
\end{proposition}
\begin{proof}
For an ideal $I$ as in the introduction write $\bar I$ for its image in
$A$. In degree $t$ take the span of $P_t(\dim\bar I_t)$ in $B$. These
are the \emph{ideal} pieces: their shadows lie in the next pieces by
\eqref{eq:shadow} and Lemma~\ref{lem:CL}. Their inverse image in the
polynomial ring gives $J$ by \eqref{eq:hilbert}. Conversely, apply EGH to
the inverse image of the ideal generated by $U$ in $A$. Its pieces in
degrees $t,t+1$ are $U,A_1U$. The corresponding ideal in $B$ has pieces
of the same dimensions, so Lemma~\ref{lem:pivots} with $D=k$ gives the
bound. This also proves that any comparison ideal can be recompressed.
\end{proof}

\subsection{Field extensions and extra variables}
Regularity, the dimensions of homogeneous pieces and the dimensions of
multiplication images are preserved by a field extension. The exponents of
a monomial comparison ideal over the extension define the same comparison
over $k$. In particular we may pass to an algebraic closure without any
descent of the coefficient algebra. Linear members of the regular sequence
can be put first and eliminated; in the comparison one restores their
variables as generators. Henceforth all original degrees are at least two.

We use that homogeneous regular sequences of positive degrees in a
polynomial ring are permutable: the ideal has height the length of the
sequence, so the forms are part of a system of parameters at the homogeneous
maximal ideal, where the ring is Cohen--Macaulay. Regularity there suffices
by homogeneity. Replacing members by positive powers or taking their bases
preserves height and hence regularity. If $q>n$, the complete intersection
$A$ has positive depth, so its irrelevant ideal is not associated. Over an
infinite field the finitely many associated primes therefore omit a common
linear form, by avoidance of proper linear subspaces.

The passage from a full sequence to extra variables for a fixed degree
list is the classical reduction of Caviglia--Maclagan
\cite[Propositions~3 and~10]{CM}. We use the one-linear-form step of
\cite[Proposition~3.1]{CDSS}, tracking the family of sequences to which
it applies.

\begin{proposition}\label{prop:slice}
Consider a family of homogeneous regular sequences stable under field extension,
linear coordinate change and restriction modulo a linear form regular
on the complete intersection. If EGH holds for every full sequence in
the family, it holds for every sequence in the family.
\end{proposition}
\begin{proof}
Induct on $q-n$. For $q>n$ we may work over an infinite extension and
choose $x_q$ regular on $A$. Permutation puts it first, so the restricted
sequence in $S'=S/(x_q)$ is regular. For the given $I$ set
\[
       I_j=((I:x_q^j)+(x_q))/(x_q)\subseteq S',\qquad j\ge0.
\]
These ideals contain the restricted forms and $I_j\subseteq I_{j+1}$.
The map sending a lift $h$ to $x_q^jh$ identifies $(S'/I_j)(-j)$
with $x_q^j(S/I)/x_q^{j+1}(S/I)$: its kernel before
quotienting is exactly $I_j$. In particular
\[
             \Hilb_{S/I}(T)=\sum_{j\ge0}T^j\Hilb_{S'/I_j}(T).
\]
This sum is degreewise finite; $x_q$ need not be regular on $S/I$.
Replace the $I_j$ by lex-plus-powers ideals $J_j$ by induction and
Proposition~\ref{prop:shadow}. Their segments in the same box are nested
by dimension. Identifying $S'$ with the subring in the first $q-1$
variables, the sum $\bigoplus_{j\ge0}x_q^j J_j$ is therefore a monomial
ideal closed also under $x_q$. It contains the required powers and has
the required quotient series. Recompress and descend as above.
\end{proof}

\subsection{Complementary ranks of a finite box}
For scalar reflection of adjacent degrees see \cite[Lemma~12]{CM} and
\cite[Proposition~3.2]{CDSS}. For a full sequence put $s=\sum_i(d_i-1)$.
Complementation of exponents
$\alpha_i\mapsto d_i-1-\alpha_i$ reverses lex order and reverses the
edges between layers. Thus $H_t=H_{s-t}$ and, for $0\le t<s$,
$0\le u\le H_t$, $0\le v\le H_{t+1}$,
\begin{equation}\label{eq:dualbox}
 v\le H_{t+1}-L_t(u)\quad\Longleftrightarrow\quad
 u\le H_t-L_{s-t-1}(v).
\end{equation}
Indeed the left side says there is no edge from the first $u$ monomials
at $t$ to the last $v$ at $t+1$, by Lemma~\ref{lem:CL}. Applying the same
description after complementation gives the right side.

\section{The incidence space of cyclic products}\label{sec:incidence}
For the proof of Theorem~\ref{thm:B} we may assume $k$ algebraically
closed: a central extension of its algebraic closure is also a central
extension of the original field, and independence over the larger field
suffices. Write $E=S_1$, $W=S_d/F$, $c=\dim W$, and $\pi:S_d\to W$.
The point of using $d$ slots is that the products $v_1\cdots v_d$ with
$v_i\in E$ span $S_d$ even when pure $d$th powers do not.

\subsection{Contractions}
For $\lambda\in W^*$ let
\[
    Q_\lambda(v_1,\ldots,v_d)=\lambda\pi(v_1\cdots v_d).
\]
This is a symmetric multilinear form, nonzero when $\lambda\ne0$.

\begin{lemma}\label{lem:contract}
For $0\ne\lambda\in W^*$ the locus in $E^{d-1}$ defined by
$Q_\lambda(v_1,\ldots,v_{d-1},-)=0$ has codimension at least two.
\end{lemma}
\begin{proof}
If it contained a divisor, the nonzero coordinates of the contraction
would have a common nonconstant prime factor in the polynomial ring on
the slots. This factor is multihomogeneous: the lowest and highest
degrees of a product in any one slot are the sums of the corresponding
degrees of its factors. In every slot used by the factor it exhausts the
available degree one. We obtain a factorization
\[
 Q_\lambda=A(v_i:i\in I)B(v_j:j\notin I),\qquad
 \varnothing\ne I\subseteq\{1,\ldots,d-1\}.
\]
Choose one slot on each side. Fix the other arguments on the second
side so that its contraction $b$ is a nonzero linear functional. Every
contraction $a$ on the first side then satisfies
$a(u)b(v)=a(v)b(u)$ by symmetry, so $a\in kb$. Thus in the chosen slot
the whole tensor takes values in this one line of $E^*$. By symmetry
the same is true in every slot. In a basis beginning with $b$ only the
coefficient of $b^{\otimes d}$ can be nonzero.

It follows on all products, hence on $S_d$, that $\lambda\pi$ is a
nonzero multiple of evaluation at the point represented by $b$. It
annihilates $F$, contrary to basepoint-freeness. No recovery of a tensor
from its diagonal values is involved.
\end{proof}

\subsection{Open charts and independent parameters}
Choose an integer
\begin{equation}\label{eq:N}
 N\ge\max\{2,2c,\dim S_{d-1}+1\}.
\end{equation}
In each of $N$ blocks take $d$ slots $\ell_{b,a}\in E$ indexed by
$a\in\ZZ/d\ZZ$, with representatives $0,\ldots,d-1$. Set
\begin{equation}\label{eq:incidence}
 h(\ell)=\sum_{b=1}^N\prod_{a=0}^{d-1}\ell_{b,a},\qquad
 X=\{\ell\in E^{Nd}:\pi h(\ell)=0\}.
\end{equation}
For a choice $o=(o_1,\ldots,o_N)$ of one omitted slot in each block,
the non-omitted slots form a base $E^{N(d-1)}$. On this base consider
the map in the omitted entries
\begin{equation}\label{eq:phi}
 \Phi_o:E^N\longrightarrow W,\qquad
 (v_b)_b\longmapsto\pi\Big(\sum_b v_b\prod_{a\ne o_b}\ell_{b,a}\Big).
\end{equation}
Let $X_o$ be the part of $X$ over the locus of surjectivity, and put
$X^\circ=\bigcap_o X_o$.

\begin{proposition}\label{prop:chart}
Each $X_o$ is a kernel vector bundle over an open in $E^{N(d-1)}$.
The complement of this base open and the complement of $X^\circ$ in
$X_o$ both have codimension greater than $N$. The common open is smooth,
irreducible and nonempty. The map $h:X^\circ\to F$ is dominant, as is the
projection to the $d$ slots of any prescribed block.
\end{proposition}
\begin{proof}
If $c>0$, a fixed obstruction $[\lambda]\in\PP(W^*)$ to surjectivity
imposes the condition in Lemma~\ref{lem:contract} in each of $N$ disjoint
blocks. Varying $[\lambda]$ costs at most $c-1$ dimensions. Thus the bad
base locus has codimension at least $2N-c+1$. Over its complement the
kernel bundle has rank $qN-c$, so $X_o$ is smooth irreducible of
dimension $qdN-c$.

Even if we allow all $qN$ omitted coordinates over a bad base point, the
part of $X$ over the bad locus has dimension at most $qdN-(2N-c+1)$.
This estimate for \emph{each} choice of omitted slots bounds its bad part
inside \emph{every} good chart. The codimension there is at least
\[
                     2N-2c+1\ge N+1.
\]
There are only finitely many choices. Their common good open is therefore
dense in each chart. If $c=0$ there are no deletions and $X^\circ=E^{Nd}$.

For dominance, fix one chart. Choose the products of its $d-1$ retained
slots to include all the monomials of degree $d-1$. Before applying $\pi$,
the map in \eqref{eq:phi} then surjects onto $S_d$. Its inverse image of
$F$ maps onto $F$ and lies over a good base point. To prescribe a whole
block, use the other $N-1$ blocks to achieve this surjectivity and
compensate for the prescribed product. The bound \eqref{eq:N} permits
this. Restriction from the chart to the dense open preserves both
dominances.
\end{proof}

\section{Integral rank divisibility}\label{sec:rank}
We work with all $r$ copies at once. Put
\[
  \cX=(X^\circ)^r,\qquad
  H=\bigotimes_{\nu=1}^r\bigotimes_{b=1}^N k^d,\qquad
  M=\dim H=d^{Nr},\qquad K=k(\cX).
\]
The product is integral over the algebraically closed field. Index a
block by $\beta=(\nu,b)$ and a basis state of $H$ by
$\mathbf a=(a_\beta)_\beta$. The torus $\mathbb T=(\mathbb G_m)^{dNr}$
acts by
\begin{equation}\label{eq:torus}
 \ell_{\beta,a}\longmapsto
    t_{\beta,a+1}t_{\beta,a}^{-1}\ell_{\beta,a},\qquad
 e_{\mathbf a}\longmapsto\Big(\prod_\beta t_{\beta,a_\beta}\Big)e_{\mathbf a}.
\end{equation}
For each block allow a generator rotating its parameters by
$\ell'_{\beta,a}=\ell_{\beta,a-1}$ and shifting the corresponding basis
index forward by one. It may also scale all slots of any other block by
a common $d$th root of unity, with no further action on $H$. These
operations preserve each cyclic product and permute the good charts;
the common open, unlike an individual chart, is stable. The rotations
normalize the torus, permuting its coordinate characters independently
in the different blocks. The specific scalars will be fixed in
Section~\ref{sec:pencils}.

\begin{theorem}[Rank divisibility]\label{thm:rank}
Assume $k$ is algebraically closed as in Section~\ref{sec:incidence}.
Let $U_K\subseteq H\otimes_k K$ be a rational family of subspaces
equivariant for every element of $\mathbb T(k)$ in \eqref{eq:torus}
and the independent rotations just described.
If $\rho=\dim_K U_K$, then $d^{Nr}\mid\rho$.
In particular $\rho$ is zero or $M$.
\end{theorem}

The key coefficient will pick one projective line in each block.
We need it twice: rotations identify its values on all choices, and a
diagonal sums these values to the rank. With $r$ families the coefficient
has total degree $Nr$, although we may delete loci of codimension only
$N+1$. Keeping track of the degree in each family resolves this discrepancy.

We use ordinary, nonequivariant groups. Coherent $G_0$ restricts
surjectively to opens by localization \cite[\S7]{Quillen},
\cite[V.2.6.2]{Weibel}. On smooth quasi-projective varieties finite
locally free resolutions identify vector-bundle $K_0$ with $G_0$
\cite[V.3.4]{Weibel}. Here vector-bundle pullback is an isomorphism:
compactify the bundle by a hyperplane at infinity and apply the projective
bundle formula \cite[V.1.5]{Weibel}. The tautological line becomes trivial
on the complement, giving surjectivity by localization, and the zero
section gives injectivity.

For homological Chow groups, even on a singular base, we use localization,
compatibility of exterior products with proper pushforward and flat
pullback, and the bundle formulas \cite[\S\S1.7--1.10, 3.3]{Fulton}.
On smooth varieties we use the intersection ring and the natural Chern
character from $K_0$ to rational Chow groups
\cite[\S3.2 and Chapters~8, 15]{Fulton}.

\subsection{Twisting the parameter space}
For each family take $P_\nu=(\PP^1)^{Nd}$ with one factor for every slot;
write $P_* =\prod_\nu P_\nu$. Let $\cL_{\beta,a}$ be the pullback of
$\mathcal O(1)$ from the corresponding line and $u_{\beta,a}=c_1(\cL_{\beta,a})$.
Replace each slot by a vector in the bundle
\[
               E\otimes\cL_{\beta,a+1}\otimes\cL_{\beta,a}^{-1}.
\]
The twists cancel around each cycle. Hence the equation and open
conditions of Section~\ref{sec:incidence} make sense over $P_\nu$.
Write $p_\nu:\widetilde X_\nu\to P_\nu$ for this twisted common open and
\[
 p:\widetilde X=\prod_\nu\widetilde X_\nu\longrightarrow P_*,\qquad
 \cV=\bigotimes_\beta\Big(\bigoplus_{a=0}^{d-1}\cL_{\beta,a}\Big).
\]
In frames of the lines the parameter family is locally a product with
$\cX$, and the state bundle $p^*\cV$ has fiber $H$. Frame changes on both
sides are precisely the associated weights in \eqref{eq:torus}.

For a fixed choice of omitted slots, the construction over each $P_\nu$
consists of four steps: take the vector bundle of non-omitted entries,
restrict to the surjectivity open, take the kernel vector bundle of
\eqref{eq:phi}, and restrict to the common good open. By local triviality
both deletions are of codimension $>N$ by Proposition~\ref{prop:chart}.
All intermediate spaces are smooth quasi-projective. In particular,
applying the four steps one factor at a time gives a surjection
\begin{equation}\label{eq:Ksurj}
          p^*:K_0(P_*)\longrightarrow G_0(\widetilde X)=K_0(\widetilde X).
\end{equation}

\subsection{The kernel in separate degrees}
Use the squarefree basis of
\[
 R=\CH^*(P_*)_{\QQ}=\QQ[u_{\beta,a}]/(u_{\beta,a}^2).
\]
The family degree of a monomial in family $\nu$ counts the variables
whose block has first index $\nu$. Let $J$ be the span of monomials with
family degree $>N$ in at least one family.

\begin{lemma}\label{lem:product}
The kernel of $p^*:R\to\CH^*(\widetilde X)_{\QQ}$ is contained in $J$.
\end{lemma}
\begin{proof}
At each intermediate product $\prod_\nu T_\nu$ we claim that the map from
$R$ is onto and its kernel is contained in $J$. This holds initially,
and a vector-bundle step is an isomorphism. For a deletion of a closed
$Z\subset T_\nu$ put $T'=\prod_{\mu\ne\nu}T_\mu$. By localization the
restriction is onto and the new kernel on the previous space consists
of pushforwards of classes from $Z\times T'$.

Even if $Z$ is singular, the homological Chow groups of
$Z\times\prod_{\mu\ne\nu}P_\mu$ are generated by products of cycles on
$Z$ and hyperplane monomials in the other factors, by the projective
bundle formula. Perform the already completed steps of the other factors
with $Z$ held fixed. Vector-bundle pullbacks and open restrictions are
surjective, with the appropriate dimension shifts, and preserve these
products. Thus the same generators suffice on $Z\times T'$. This accounts
also for classes not initially represented by product subvarieties.

Pushing a generator forward, the factor in $T_\nu$ is zero or has
codimension at least $\codim(Z,T_\nu)>N$. Lift this factor alone to
$P_\nu$ in the same codimension, using the single-factor surjections.
Multiplying by the other hyperplane monomials gives a lift in $J$.
Every other lift differs by the preceding kernel, already in $J$.
Induction proves the claim.
\end{proof}

In particular we do not assume a K\"unneth formula for the Chow groups
of the opens, a multigrading on the target, or a bound $>Nr$ on the
codimension of a deletion. The last bound would not follow from the
one-family construction.

\subsection{The sheaf, its lift and the diagonal}
\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Regard $U_K$ as a rational map to the Grassmannian of $\rho$-planes in
$H$. In frames it gives a rational subspace of $p^*\cV$. Equivariance
for constant torus elements is an identity in the torus variables by
density over the infinite field, so these subspaces glue under changes of
frames. Intersect the generic subspace with the ambient locally free
sheaf to define $\cE\subseteq p^*\cV$. On a domain chart with free
ambient module this intersection is the kernel of rational linear
equations with denominators cleared. It is coherent and localizes
correctly. The construction respects the rotation isomorphisms over the
permuted base. On a nonempty open $O$ in the model fiber $\cX$ a nonzero
generic minor exhibits the plane as a graph of regular functions (the
zero-rank case is immediate). In a frame chart $B\times\cX$ these
equations involve only the fiber coordinates. On all of $B\times O$,
$\cE$ is therefore the pullback of that graph subbundle, with locally
free quotient. This includes the points used on the diagonal below.

Choose an integral class $\eta\in K_0(P_*)$ lifting $[\cE]$ by
\eqref{eq:Ksurj}. We are lifting a class, not asserting that the sheaf
is pulled back. Write
\begin{equation}\label{eq:ch}
              \ch(\eta)=\sum_I c_I\prod_{(\beta,a)\in I}u_{\beta,a}.
\end{equation}
Every $c_I$ is an integer. Indeed the iterated projective bundle formula
generates $K_0(P_*)$ over $\ZZ$ by products of the classes
$[\cL_{\beta,a}]-1$, and $\ch([\cL_{\beta,a}]-1)=u_{\beta,a}$ since
$u_{\beta,a}^2=0$. This integrality uses the particular base, not a
general integral Chern character.

By naturality and Lemma~\ref{lem:product}, the coefficients in
\eqref{eq:ch} with degree at most $N$ in \emph{each} family are
independent of the lift. Each rotation permutes the projective lines of
one block and the corresponding summands of $\cV$; additional constant
scalings act on fibers. Pulling back $\eta$ by that permutation yields
another lift of the same class by equivariance. The coefficients selecting
exactly one slot from each block therefore agree, say with value $C\in\ZZ$:
these monomials have family degrees $(N,\ldots,N)$ and form one orbit.
No averaging or invariant choice of lift is required.

Now let $\Delta:(\PP^1)^{Nr}\to P_*$ identify the $d$ projective lines
within each block. Denote their common line bundle by $\cL_\beta$ and
its first Chern class by $u_\beta$. All parameter twists become trivial.
Choose a constant $k$-point of the model fiber on the subbundle open
above. It defines $\sigma:(\PP^1)^{Nr}\to\widetilde X$ with
$p\sigma=\Delta$. Taking identical frames within each block, the remaining
frame change fixes the parameters and acts on every state by the same
scalar. Consequently, with $\Lambda=\bigotimes_\beta\cL_\beta$,
\[
       \sigma^*\cE\simeq\Lambda^{\oplus\rho},\qquad
       \ch(\Delta^*\eta)=\rho\prod_\beta(1+u_\beta).
\]
Here pullback is in vector-bundle $K_0$ on the smooth spaces. The sheaf
is locally free near the section, so the pulled-back class is represented
by the displayed bundle. No flatness of the diagonal is asserted.

In the pullback of \eqref{eq:ch} a repeated block gives zero, and a
missing block cannot contribute to $\prod_\beta u_\beta$. Its coefficient
is thus the sum of the $d^{Nr}$ equal integers $C$. Comparing gives
\[
                         \rho=d^{Nr} C.
\]
This is an equality in rational Chow coordinates with integral coefficients,
not an equality of scalars in $k$; it retains the full characteristic
factor of $d^{Nr}$.
\end{proof}

\section{Commuting pencils over a division ring}\label{sec:pencils}
Put $m=d$ in characteristic zero. In characteristic $p>0$ write
$d=mp^e$ with $p\nmid m$, allowing $e=0$. Choose a primitive $m$th root
$\omega\in k$, with $\omega=1$ for $m=1$.

\begin{lemma}[Skew sums]\label{lem:skew}
In a $k$-algebra, if $BA=\omega AB$ then $(A+B)^d=A^d+B^d$.
\end{lemma}
\begin{proof}
For $m>1$ the coefficient of $A^{m-j}B^j$ in the ordered expansion,
$0<j<m$, is
\[
          \prod_{i=1}^j\frac{1-\omega^{m-j+i}}{1-\omega^i}=0.
\]
Indeed, right multiplication by $A+B$ gives the recurrence
$c_{a+1,j}=\omega^j c_{a,j}+c_{a,j-1}$ with outer entries one; the
displayed product with $m$ replaced by $a$ satisfies this recurrence up
to row $m$ by putting the fractions over a common denominator. At row
$m$ every denominator shown is nonzero and the numerator contains
$1-\omega^m$. Thus $(A+B)^m=A^m+B^m$. This identity is automatic for
$m=1$. The two $m$th powers commute, so ordinary Frobenius gives the
remaining $p^e$ factor in positive characteristic.
\end{proof}

\subsection{The clock and the shift}
Suppress the family index for a moment. On the $b$th factor set
\[
 T_b(x)e_a=\ell_{b,a}(x)e_{a+1},\qquad C_be_a=\omega^a e_a,
 \qquad R_be_a=e_{a+1}.
\]
Operators on a single factor act by the identity elsewhere. The identities
\[
 C_bT_b=\omega T_bC_b,\qquad C_b^d=1,\qquad
 T_b^d=\Big(\prod_a\ell_{b,a}\Big)I_H
\]
include the wrap from $d-1$ to $0$ since $\omega^d=1$. Put
\begin{equation}\label{eq:pencil}
     B_b=(C_1\cdots C_{b-1})T_b,\qquad Y=\sum_{b=1}^N B_b.
\end{equation}
For $b<b'$ we have $B_{b'}B_b=\omega B_bB_{b'}$. Thus each new
summand satisfies the same relation with the entire preceding sum.
Lemma~\ref{lem:skew} gives
\begin{equation}\label{eq:power}
             Y^d=\sum_b B_b^d=\Big(\sum_b\prod_a\ell_{b,a}\Big)I_H=hI_H.
\end{equation}
For example, when $d=6$ in characteristic two, the cubic step removes
mixed terms using a clock of order three, and the commuting terms are
then squared. In characteristic three the order is two and the last
step cubes the commuting terms.

The torus law \eqref{eq:torus} transforms $Y$ by conjugation: every arrow
has weight target divided by source. For rotation of block $b$ use
\[
 (g_b\ell)_{j,a}=\begin{cases}
   \ell_{j,a}&j<b,\\
   \ell_{b,a-1}&j=b,\\
   \omega^{-1}\ell_{j,a}&j>b.
 \end{cases}
\]
Other families are unchanged. Indeed $R_b C_b R_b^{-1}=\omega^{-1}C_b$,
and every later summand in \eqref{eq:pencil} contains this clock exactly
once. Hence $Y(g_b\ell)=R_bY(\ell)R_b^{-1}$. The corrections preserve
the products because $\omega^d=1$. The rotations commute and their
orders divide $d$; the argument does not require that these orders be
invertible in $k$.

\subsection{Division and independent generic powers}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Continue over the algebraic closure as in Section~\ref{sec:incidence};
we do not use density of torus points over a finite ground field.
Use $r$ independent copies of \eqref{eq:pencil} on the space $H$ of
Section~\ref{sec:rank}. Let $\Gamma=\mathbb T(k)\rtimes(\ZZ/d\ZZ)^{Nr}$
act by the torus and corrected rotations, the latter permuting the torus
coordinates. Write $R(g)$ for its state action.
Inside $\Mat_M(K)$ take the unital subring
\begin{equation}\label{eq:division}
 D=\{A:A(g\ell)=R(g)A(\ell)R(g)^{-1}\text{ rationally for all }g\in\Gamma\}.
\end{equation}
If $A\ne0$ its image is an equivariant rational family of positive
generic rank. Theorem~\ref{thm:rank} forces this rank to be $M$. Thus
$A$ has an inverse in $\Mat_M(K)$ and taking inverses in the conjugation
identity shows $A^{-1}\in D$. This proves division at the generic point,
not for matrices obtained by evaluating the parameters at a closed point.

Every coefficient of $Y_\nu$ satisfies \eqref{eq:division}. Pencils in
different families commute since they act on disjoint groups of tensor
factors. The scalar matrices from $L=K^\Gamma$ are central in $D$; we
need neither an identification of the whole center nor centrality of $K$
in $D$. By \eqref{eq:incidence} and \eqref{eq:power}, each $Y_\nu^d$
is a member $h_\nu$ of $F\otimes_k L$: its coefficients are invariant.
The product of the dominant maps of Proposition~\ref{prop:chart} is
dominant onto $F^r$. Its coordinate functions in the $r$ copies of a
basis of $F$ are therefore jointly algebraically independent.
\end{proof}

\begin{corollary}[Short coefficient words]\label{cor:words}
For the pencils constructed in \eqref{eq:pencil}, fix integer lengths
$0\le a_\nu<d$. Products of ordered words of these lengths in the
respective coefficients $b_{i\nu}$, taken in fixed family order, are
linearly independent over $k$. A word of length zero is the unit.
\end{corollary}
\begin{proof}
In each family choose one block. Read a product of matrices from right
to left and take the entry from a fixed state to the state advanced by
$a_\nu$ in that block alone in each family. Fewer than $d$ steps permit
no complete turn, so all steps in the family must use the chosen block.
The entry is a nonzero clock scalar times a monomial in coefficients of
distinct successive slots. Different ordered words give different
monomials. The joint projection to these chosen blocks is dominant by
Proposition~\ref{prop:chart} and independence of the families, proving
the assertion. Interleavings of different families are not asserted
independent.
\end{proof}

Not every pencil satisfying Theorem~\ref{thm:B} has this word property. In
characteristic three take $F=\langle x^3,y^3\rangle$,
$D=L=k(s,t)$ for independent indeterminates $s,t$, and $Y=sx+ty$.
The power has independent coordinates $s^3,t^3$, yet $st=ts$.

\section{Graded transfer and equal degrees}\label{sec:graded}
For a division ring $D$ with central subfield $L$, write
$P=D[x_1,\ldots,x_q]$, graded with $D$ in degree zero. On a right
$D$-space we use left multiplication by $z\in P$, whose initial image
is $zP$. Commuting operators descend through one another's images. On
left spaces reverse the sides. In either case Hilbert series use the
dimension on the indicated side.

\subsection{Replacing powers by operators}
Call a commuting list of homogeneous operators of positive degree on a
graded $D$-space, $D$-linear on the indicated side,
\emph{permutably regular} if each is injective modulo the sum of the
images of any subset of the others. This is the usual successive
injectivity condition in all orders.

\begin{lemma}\label{lem:powers}
If a permutably regular list contains $z^a$, with $a\ge1$ and $z$ a
homogeneous operator of the same linearity commuting with the other
operators, then replacing $z^a$ by $z$ preserves
permutable regularity. This works for right and left spaces.
\end{lemma}
\begin{proof}
Work modulo any subset of the remaining operators, on a space $M$.
Injectivity of $z^a$ implies injectivity of $z$. To test another operator
$w$ modulo $z$, take the preceding subset to exclude $w$ and suppose
$wv=zu$. Then
\[
                 w z^{a-1}v=z^a u.
\]
Injectivity of $w$ modulo $z^aM$ gives $z^{a-1}v\in z^aM$. Cancellation
gives $v\in zM$. The subset was arbitrary, so this also tests $w$ after
any intervening operators in an ordering. The proof is independent of
the scalar side.
\end{proof}

The extension from $L[x]$ to $P$ is free on both sides by choosing an
$L$-basis of $D$. A central homogeneous regular sequence over $L$ is thus permutably
regular on $P$. In each replacement we use the actual exact sequences,
for an injective homogeneous operator of degree $b$ on a successive quotient,
\begin{equation}\label{eq:exact}
      0\longrightarrow M_{t-b}\xrightarrow{\ z\ }M_t
           \longrightarrow (M/zM)_t\longrightarrow0.
\end{equation}
They multiply the series by $1-T^b$. No assertion about graded dimensions
is obtained from an ungraded Grothendieck group.

\begin{proposition}[Section bases]\label{prop:bases}
For \eqref{eq:centraldata} let
$C=P/(g_1,\ldots,g_m,h_1,\ldots,h_\ell)$, a quotient by central equations.
For the sections of \eqref{eq:sections} one has
\begin{equation}\label{eq:seriesV}
 \Hilb_V(T)=\Hilb_{V^{\mathrm l}}(T)=\prod_{i=1}^m\ci{e_i},\qquad
 \Hilb_C(T)=\Hilb_V(T)\prod_{j=1}^\ell\ci{p_j}.
\end{equation}
Choose homogeneous lifts in $C$ of a homogeneous right $D$-basis of $V$,
preserving degrees. Extend the choice right $D$-linearly to a graded
section $v\mapsto\widetilde v$ of $C\to V$. A homogeneous right basis
of $C$, with $v$ ranging over the chosen basis, is
\begin{equation}\label{eq:basis}
          Y^\alpha\widetilde v,\qquad 0\le\alpha_j<p_j.
\end{equation}
On the left, extend homogeneous lifts from $V^{\mathrm l}$ left
$D$-linearly and put $Y^\alpha$ on the right.
\end{proposition}
\begin{proof}
Start with the central list and replace the powers one at a time by
Lemma~\ref{lem:powers}. Replacing a degree-$p_j$ operator by a linear one
changes the numerator factor $1-T^{p_j}$ to $1-T$ by \eqref{eq:exact}.
This gives \eqref{eq:seriesV}. Since $h_j=Y_j^{p_j}$, the natural map
$C\to V$ has kernel $\sum_j Y_j C$. Modulo this sum the lifts span.
Express the remainder as $\sum_j Y_j w_j$ and repeat on the $w_j$ in
smaller degree. The $Y_j$ commute with one another, and overflow at
exponent $p_j$ vanishes in $C$. Thus \eqref{eq:basis} spans with scalars
on the right. Its counting series agrees degree by degree with $\Hilb_C$
by \eqref{eq:seriesV}, proving independence. Reverse sides for the left
basis. The argument includes $p_j=1$.
\end{proof}

\subsection{Scalar spaces and shadow pivots}
For $A=S/(f_1,\ldots,f_n)$, write $A_D=A\otimes_kD$ and, for a
$k$-subspace $U\subseteq A_t$, put $U_D=U\otimes_k D$. Its right dimension
is $\dim_k U$. Any pencil $Y=\sum_i x_i b_i$ satisfies
\begin{equation}\label{eq:scalar}
     Y(u\otimes a)=\sum_i x_i u\otimes b_i a,\qquad
     YU_D\subseteq (\lin U)_D.
\end{equation}
The inclusion is for an extended \emph{scalar} subspace, not for every
right subspace of $A_D$. In particular it is applied before taking any
of the layers of Section~\ref{sec:layers}.

\begin{proof}[Proof of the equal-degree assertion of Theorem~\ref{thm:A}]
By Proposition~\ref{prop:slice} assume $q=n$. A full homogeneous regular
sequence has finite-colength ideal and hence no common projective zero.
Its members of common degree $d$ form a basis of their span $F$, since
regularity in any order precludes redundancy. Apply Theorem~\ref{thm:B}
with $r=n$. The matrix of the $h_i$ in this basis has nonzero determinant
in $L$ by algebraic independence. Consequently
\[
     (h_1,\ldots,h_n)=(f_1,\ldots,f_n)\quad\text{in }L[x].
\]
The $h_i$ form a homogeneous system of parameters, hence a regular
sequence. In Proposition~\ref{prop:bases} we have $C=A_D$, $m=0$ and
all $p_j=d$. The section has series $1$ and its unit lifts to $1$.
Thus the $Y^\alpha$ with $0\le\alpha_i<d$ are a right basis; in particular
$Y_1^{d-1}\cdots Y_n^{d-1}\ne0$. Equivalently the map
\[
 B\otimes_kD\longrightarrow A_D,\qquad y^\alpha a\longmapsto Y^\alpha a
\]
is an isomorphism of graded right spaces intertwining multiplication by
$y_i$ with left multiplication by $Y_i$. It need not be a $D$-algebra map.

In that basis the $\dim_k U$ leading monomials of a right echelon basis
of $U_D$ have every surviving increment as a pivot of a product. Terms
overflowing the box vanish. By Lemma~\ref{lem:pivots} and \eqref{eq:scalar},
\[
  \dim_k\lin U=\dim_D(\lin U)_D
     \ge\dim_D\sum_iY_iU_D\ge L_{d^{[n]},t}(\dim_k U).
\]
Proposition~\ref{prop:shadow} now proves the claim, including $n=1$.
\end{proof}

Division is essential for this dimension argument. For example, in the
squarefree box on four variables and for $0\ne v\in k^4$, the space
$B_1\otimes kv\subset B_1\otimes k^4$ has dimension four and shadow
dimension six, not at least $4L_1(1)=12$. Dividing arbitrary matrix-space
dimensions by the size of a block cannot replace elimination over $D$.

\section{Removing the largest block}\label{sec:layers}
Let $q=n=m+r$, $m\ge0$, $r\ge1$ and $d\ge2$. Fix any full homogeneous
regular sequence $g_1,\ldots,g_m,f_1,\ldots,f_r$ in $S$ with degrees
$(\be,d^{[r]})$, where $\be$ is empty or $2\le e_1\le\cdots\le e_m<d$.
Write $I_0$ for its
ideal, $G=(g_1,\ldots,g_m)$, and $A=S/I_0$. Now use
\begin{equation}\label{eq:whole}
                          F=(I_0)_d,
\end{equation}
not merely the span of the last $r$ equations. At each projective point
some generator is nonzero, and multiplying it by a power of a coordinate
nonzero there gives a member of $F$ nonzero at that point. Thus $F$ is
basepoint-free. The images of the $f_j$ are a basis of $F/G_d$. They span
by degree, and a dependence would make a member redundant modulo the
others, in contradiction to regularity after permutation.

Use Theorem~\ref{thm:B} with this $F$ and $r$. The matrix of the images
of the $h_j$ in $F/G_d$ is invertible over $L$: its determinant as a
polynomial on $F^r$ does not vanish on the tuple $(f_1,\ldots,f_r)$.
Lifting the two basis changes modulo $G_d$ proves the ideal equality
\begin{equation}\label{eq:replacement}
   (g_1,\ldots,g_m,h_1,\ldots,h_r)=I_0L[x]\quad\text{in }L[x].
\end{equation}
These new generators are again parameters, hence regular. Therefore
\eqref{eq:sections} with $\ell=r$ and $p_j=d$ is defined, and
Proposition~\ref{prop:bases} gives $C=A_D$ with its graded right basis
of lifted section elements. Only the section, not $A_D$, has Hilbert
series $\prod_i\ci{e_i}$.

\subsection{Leading layers}
Order the indices $\alpha\in\{0,\ldots,d-1\}^r$ by increasing total
degree and then increasing lexicographic order. For a right subspace
$H'\subseteq (A_D)_t$ define $H'_\alpha\subseteq V_{t-|\alpha|}$ as
follows. Use the chosen homogeneous lifts to write each vector uniquely as
\[
                         \sum_\gamma Y^\gamma\widetilde v_\gamma.
\]
Take the image $v_\alpha$ of the subspace on which $v_\gamma=0$ for all
$\gamma<\alpha$. Thus the leading index is the \emph{least} nonzero one.
Successive kernels give
\begin{equation}\label{eq:layers}
                     \dim_D H'=\sum_\alpha\dim_D H'_\alpha.
\end{equation}

\begin{lemma}[Layer transfer]\label{lem:layer}
If the section just constructed satisfies \eqref{eq:Q} in every degree
for every right subspace, then $A$ satisfies \eqref{eq:shadow}.
\end{lemma}
\begin{proof}
For $U\subseteq A_t$ take the layers $U_\alpha$ of $U_D$ and $W_\alpha$
of $(\lin U)_D$. In each target layer we have both inclusions
\begin{equation}\label{eq:incoming}
  \lin U_\alpha\subseteq W_\alpha,\qquad
  U_{\alpha-\eps_j}\subseteq W_\alpha\quad(\alpha_j>0),
\end{equation}
where $\eps_j$ denotes a coordinate vector. For the first, the central
variable $x_i$ commutes past $Y^\alpha$. The difference
$x_i\widetilde v-\widetilde{x_iv}$ lies in $\sum_jY_j C$, so after
multiplication by $Y^\alpha$ all its surviving terms have strictly higher
total index degree. Later layers cannot affect the current layer, even if
the diagonal image is zero. For the second inclusion, use
\eqref{eq:scalar} on the scalar extension before projecting. Left
multiplication by $Y_j$ translates each surviving index by $\eps_j$,
preserving order; all other terms vanish. Neither argument substitutes a
noncentral coefficient into a scalar equation.

For every $\alpha$ take the initial segment $M_\alpha$ of size
$\dim_D U_\alpha$ in degree $t-|\alpha|$ of the $\be$-box. Attach suffix
exponent $\alpha$ to each of its monomials. The resulting set in the full
box has size $\dim_k U$ by \eqref{eq:layers}. Its shadow at suffix $\alpha$
identifies in the small box with
\begin{equation}\label{eq:union}
             \partial M_\alpha\ \cup\!
               \bigcup_{j:\alpha_j>0} M_{\alpha-\eps_j}.
\end{equation}
All these sets are initial segments of the same degree by
Lemma~\ref{lem:CL}. Their union has size the maximum of their sizes,
not their sum. Each size is at most $\dim_D W_\alpha$ by \eqref{eq:Q}
and \eqref{eq:incoming}. Sum over $\alpha$ and apply Lemma~\ref{lem:CL}
in the full box. This gives $L_{(\be,d^{[r]}),t}(\dim_k U)\le\dim_k\lin U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}, part 1]
The section in \eqref{eq:replacement} is among the data quantified over
in $\SecQ(\be)$. Apply Lemma~\ref{lem:layer} and
Propositions~\ref{prop:shadow} and~\ref{prop:slice}.
\end{proof}

\section{Duality and strict growth for sections}\label{sec:duality}
Return to arbitrary homogeneous data \eqref{eq:centraldata}, with ordered
residual degrees and arbitrary positive exponents $p_j$.
In this section and the next, put $q=m+\ell$,
$s=\sum_i(e_i-1)$ and $b=\sum_j(p_j-1)$. The variables act centrally
on both modules. Each is generated by its degree-zero element $1$ over
the polynomial ring on the appropriate side. In particular scalar
monomials span each graded piece over $D$ on that side.

\subsection{A pairing across the two quotients}
\begin{lemma}\label{lem:pair}
There are perfect pairings
\begin{equation}\label{eq:pair}
 V^{\mathrm l}_{s-t}\times V_t\longrightarrow D,\qquad
 \langle w,v\rangle=\tau(wY_{\rm top}v),\qquad
 Y_{\rm top}=\prod_jY_j^{p_j-1},
\end{equation}
left $D$-linear in the first argument and right $D$-linear in the second.
Each $x_i$ is self-adjoint for these pairings.
\end{lemma}
\begin{proof}
Let $C_0'=L[x]/(g_1,\ldots,g_m,h_1,\ldots,h_\ell)$, so that
$C=C_0'\otimes_L D$. Its scalar socle is one-dimensional in degree
$s+b$. Indeed compute $\Tor_q^{L[x]}(L,C_0')$ in two ways. The Koszul
resolution on the equations gives a single generator of internal degree
$\sum_i e_i+\sum_j p_j$; the Koszul complex on the variables gives the
socle shifted up by $q$. Every nonzero homogeneous element has a nonzero
monomial multiple in the socle, by taking a multiple of maximal degree.
Hence projection onto a nonzero top coordinate gives a perfect
complementary-degree multiplication pairing. This argument does not use
a trace or a Jacobian in the ground field.

Extend that coordinate to a $D$-bimodule functional $\tau:C\to D$,
zero off the top degree. The pairing on $C$ is still perfect, as is seen
in dual scalar bases. In \eqref{eq:pair} lifts are multiplied in $C$.
The left relations end with a $Y_j$ and the right relations start with
one; the inserted $Y_{\rm top}$ kills both because the $Y_j$ commute and
$Y_j^{p_j}=0$ there. Moreover $v\mapsto Y_{\rm top}v$ injects the right
section into $C$ by the top layer of \eqref{eq:basis}, with degree shift
$b$. Likewise $w\mapsto wY_{\rm top}$ injects the left section. Perfection
on $C$ thus detects every nonzero vector on either side in the indicated
complementary degree. The dimensions agree by \eqref{eq:seriesV}, and
centrality of the variables gives adjunction.
\end{proof}

Two consequences will be used repeatedly. First, no nonzero vector of
$V_t$ can be killed by every scalar monomial of degree $s-t$, since
those monomials span the opposite piece on the left. Second, with
$U\subseteq V_t$ and $t<s$,
\begin{equation}\label{eq:perp}
 W=(\lin U)^\perp\subseteq V^{\mathrm l}_{s-t-1},\qquad
                     \lin W\subseteq U^\perp.
\end{equation}
If the left inequality holds in degree $s-t-1$, set $u=\dim_D U$,
$v=\dim_D\lin U$ and use $H_t=\dim_D V_t$. Then
$L_{s-t-1}(H_{t+1}-v)\le H_t-u$ for the $\be$-box. By
\eqref{eq:dualbox} this gives $L_t(u)\le v$, the required right inequality.
The top and higher degrees are automatic.

\subsection{Generic contraction without a determinant over a division ring}
In proving $\SecQ$ we may assume the central field $L$ infinite. Otherwise
extend $D$ to the division ring of Laurent series $D((w))$ in a central
indeterminate. A nonzero series is invertible by removing its leading
term and inverting a series with constant term one. The field $L((w))$
is central. The central sequence stays regular after extending $L$;
extension of right spaces along $D\subseteq D((w))$ is exact, preserves
dimensions and carries the presentations, subspaces and multiplication
images to their extensions. Thus the inequality upstairs implies the
original one. The same holds on the left.

\begin{lemma}\label{lem:generic}
Assume $L$ infinite. Let a matrix with entries in $D[t_1,\ldots,t_h]$, with central
indeterminates, have full column rank at one point of $L^h$. It has full
column rank on a nonempty Zariski open of $L^h$.
\end{lemma}
\begin{proof}
Choose a square row submatrix invertible at the given point and translate
the point to zero. Its rows are left independent over the polynomial
ring: in a polynomial relation take the lowest nonzero homogeneous part
of the coefficient row and multiply it by the invertible constant matrix.

The polynomial ring is a domain by leading terms. For nonzero polynomials
$a,b'$ there are nonzero $u,v$ with $ua=vb'$. Indeed, on polynomials
of degree at most $j$, the map $(u,v)\mapsto ua-vb'$ is left $D$-linear.
For $j$ sufficiently large,
\[
         2\binom{j+h}{h}>\binom{j+\max(\deg a,\deg b')+h}{h}.
\]
Thus there is a nonzero kernel vector, with neither entry zero. These
common left multiples allow elimination without division: to clear an
entry $a$ below pivot $b'$ replace its row by $u$ times that row minus
$v$ times the pivot row. Row independence persists since $u\ne0$ and
there are no zero divisors. With row and column permutations this gives
a triangular matrix with nonzero polynomial diagonal entries.

For each such entry take a nonzero scalar coordinate in the finite
$L$-span of its coefficients. All these nonzero scalar polynomials stay
nonzero on a common nonempty open because $L$ is infinite. There the
triangular matrix is invertible, so the original submatrix had full rank
as well. No finite-dimensionality over the center has been assumed.
\end{proof}

Write $\mathcal D_a=\Hom_L(L[x]_a,D)$, a right space by multiplication
of values. Contraction by $z\in L[x]_1$ is the map
$(z\varphi)(f)=\varphi(zf)$ to $\mathcal D_{a-1}$. These are divided
powers, so contraction has no integer differentiation factors.

\begin{lemma}\label{lem:contraction}
Assume $L$ infinite. If $E'\subseteq\mathcal D_a$ is a right subspace of dimension at most $a$,
then contraction by a general $z\in L[x]_1$ is injective on $E'$.
\end{lemma}
\begin{proof}
Induct on $\dim_D E'$, the zero case being trivial. A single injective
contraction suffices by Lemma~\ref{lem:generic} in bases. Otherwise choose
a variable $x$ with $xE'\ne0$; one exists by evaluation on monomials.
Then $0<\dim_D xE'<\dim_D E'$, so $\dim_D xE'\le a-1$. Induct on
$xE'$ in degree $a-1$ and on $\ker(x|_{E'})$ in degree $a$. Choose $z$
in the intersection of the two opens. If $zv=0$, then $z(xv)=x(zv)=0$,
so $xv=0$ and the second injectivity gives $v=0$, a contradiction.
\end{proof}

\subsection{Strict growth}
\begin{lemma}\label{lem:strict}
Suppose $m\ge1$, $2\le e_1\le\cdots\le e_m$, and $U\subseteq V_t$ is a
nonzero right $D$-subspace with $t\ge0$ and
\begin{equation}\label{eq:strict}
                 a=s-t\ge e_m,\qquad \dim_D U\le a-1.
\end{equation}
Then $\dim_D\lin U>\dim_D U$. The same holds on the left.
\end{lemma}
\begin{proof}
Suppose $\dim_D\lin U\le\dim_D U$. By Lemma~\ref{lem:pair},
$v\mapsto(f\mapsto\langle f\cdot1,v\rangle)$ embeds $V_t$ in
$\mathcal D_a$ and $V_{t+1}$ in $\mathcal D_{a-1}$. These embeddings
intertwine linear multiplication with contraction. By
Lemma~\ref{lem:contraction} choose $z=\sum_i z_i x_i$ injective on both
$U$ and $\lin U$. Then $zU=\lin U$. There are unique right-linear maps
$T_i:U\to U$ such that
\begin{equation}\label{eq:T}
                  x_i u=zT_i u,\qquad T_z:=\sum_i z_i T_i=1.
\end{equation}
Since $z^2$ is injective on $U$, comparison of $x_ix_ju$ and $x_jx_iu$
gives $T_iT_j=T_jT_i$.

Use specifically the top coordinate $V_s\to D$ given by pairing with
the left generator $1$, and put
\[
       \mu(u)=\langle1,z^a u\rangle,\qquad
       (\mu\circ T^\alpha)(u)=\langle x^\alpha\cdot1,u\rangle
                         \quad(|\alpha|=a).
\]
The last equality follows by iterating \eqref{eq:T}. These evaluations
separate $U$ by perfect duality. Since $a\ge e_m\ge e_j$ for every $j$,
the homogeneous relation $z^{a-e_j}g_j(x)u=0$ gives $\mu\circ g_j(T)=0$.
For $Y_j=\sum_i x_i b_{ij}$ use its relation on the \emph{left} generator
in degree one, paired with $z^{a-1}u$:
\begin{equation}\label{eq:leftcoeff}
       0=\langle Y_j,z^{a-1}u\rangle
          =\sum_i b_{ij}(\mu\circ T_i)(u).
\end{equation}
The chosen top coordinate matters here; an arbitrary right-linear
identification with $D$ could conjugate these coefficients.

On $U^*=\Hom_D(U,D)$ put $\widehat T_i(\rho)=\rho\circ T_i$. They
commute and are left $D$-linear. In the ring of \emph{additive}
endomorphisms of $U^*$ send $x_i$ to $\widehat T_i$ and $b'\in D$ to
left multiplication of values by $b'$. This defines a homomorphism from
$P$ since these multiplications commute with the $\widehat T_i$; they
need not themselves be left-linear. By \eqref{eq:leftcoeff},
$Y_j(\widehat T)\mu=0$. Taking the $p_j$th power therefore gives
$h_j(\widehat T)\mu=0$ with no bound on $p_j$. The $g_j(\widehat T)$
also annihilate $\mu$. The full central parameter ideal contains some
power $z^B$, so $\widehat T_z^B\mu=0$. But $\widehat T_z=1$, whence
$\mu=0$. Separation now forces $U=0$, a contradiction. Passing to the
opposite ring proves the left statement.
\end{proof}

\section{The separated-prefix induction}\label{sec:induction}
We prove part 2 of Theorem~\ref{thm:C} simultaneously on the right and
left. The empty prefix gives series $1$ by \eqref{eq:seriesV} and the
assertion is immediate. Suppose $m\ge1$. Set
\[
  \be'=(e_1,\ldots,e_{m-1}),\qquad c=e_m,\qquad
  s_0=\sum_{i<m}(e_i-1),\qquad s=s_0+c-1,\qquad R=\prod_{i<m}e_i.
\]
The induction hypothesis is $\SecQ(\be')$. In addition to the standing
order $2\le e_1\le\cdots\le e_m$, this step requires only $c\ge s_0$.
Work over an infinite central field as
justified in Section~\ref{sec:duality}.

\subsection{The one-dimensional intermediate section}
Temporarily omit $g_m$ and set
\begin{equation}\label{eq:M}
 M=P\Big/\Big(\sum_{i<m}g_iP+\sum_jY_jP\Big),\quad
 \Hilb_M(T)=\frac{\prod_{i<m}\ci{e_i}}{1-T},\quad V=M/g_mM.
\end{equation}
Indeed the remaining central equations before power replacement form a
one-dimensional complete intersection over $L$. Choose a linear form
$z\in L[x]_1$ regular on this central quotient by prime avoidance, as in
Section~\ref{sec:box}. Apply Lemma~\ref{lem:powers} first with $z$ as the
last equation and separately with $g_m$ as the last equation. Both $z$ and
$g_m$ are injective on $M$, and \eqref{eq:exact} gives \eqref{eq:M}.
The section $N=M/zM$ has residual degrees $\be'$: append $z$ as a pencil
of exponent one. Thus the induction hypothesis applies to $N$.

For $t\le c-2$ both degrees $t,t+1$ are unaffected by $g_m$. Filter the
pieces of $M$ by $z^aM$; the layer
$z^aM_{t-a}/z^{a+1}M_{t-a-1}$ is $N_{t-a}$ by injectivity. For a right
subspace in degree $t$ take the images of its intersections with these
filtration steps. Their dimensions sum to the original dimension. In
output layer $a$ the shadow contains the $N$-shadow of input layer $a$
and the image of input layer $a-1$ by $z$. The latter is available since
$z$ is a central linear combination of the variables. As in
\eqref{eq:union}, compress into segments of the $\be'$-box and take the
maximum of the two sizes in each layer. This gives the shadow comparison
for $(\be',\infty)$, identical to that for $(\be',c)$ in these two
degrees. On the left the same filtration gives the same conclusion.

By \eqref{eq:perp} and \eqref{eq:dualbox} the complementary assertion
follows when $s-t-1\le c-2$. We have proved the comparison in the ranges
\begin{equation}\label{eq:ranges}
                t\le c-2\qquad\text{and}\qquad t\ge s_0.
\end{equation}
When $c>s_0$ they cover all degrees. When $c=s_0$ one degree remains.

\subsection{The precise shadow at equality}
Assume $c=s_0$, so $s=2c-1$. Forgetting the last coordinate identifies
the degree-$(c-1)$ box with the entire $\be'$-box except its top, and the
degree-$c$ box with that same box except its unit. Both have size $R-1$.
The order is lex on the prefix vectors. For a proper nonempty segment
in the first layer, the unit is absent, so every member survives via
the last variable. An allowed prefix increment moves to an earlier prefix
and thus adds nothing except possibly the missing top. The first vector
is one increment below the top (decrease the last prefix exponent by
one), so the top is indeed added. Hence
\begin{equation}\label{eq:critical}
       L_{\be,c-1}(u)=u+1\quad(0<u<R-1),\qquad
       L_{\be,c-1}(R-1)=R-1.
\end{equation}
The full-space assertion on the module side holds by generation in degree
zero. We prove strict growth for every nonzero proper subspace.

The issue is that the last equation can erase a dimension of growth.
After inverting $z$, a subspace that gains only one dimension in the
first step gains at most one in each subsequent step. Duality then
leaves a small subspace on the other side, where
Lemma~\ref{lem:strict} rules out equality.

\subsection{Dehomogenizing along the regular form}
Localize at $z$ and write
\begin{equation}\label{eq:dehom}
 E=M[z^{-1}]_0,\qquad F_j=z^{-j}M_j\subseteq E\ (j\ge0),\qquad
 F_j=0\ (j<0),\qquad T_i=x_i/z,\quad f=g_m/z^c.
\end{equation}
The $T_i$ act as commuting right-linear maps, $T_z=1$, and $f=g_m(T)$.
Division by $z^j$ embeds $M_j$ in $E$. The images increase with $j$ and
exhaust $E$. By \eqref{eq:M} their dimensions are the partial sums of
the $\be'$-box Hilbert function. In particular
\[
  \dim_D F_0=1,\quad \dim_D F_{c-1}=R-1,\quad F_c=E,\quad \dim_D E=R.
\]
The map $f$ is injective by regularity of $g_m$ and hence bijective on
the finite space $E$. Passing from $M$ to $V$ gives
\begin{equation}\label{eq:criticalpieces}
       V_{c-1}=F_{c-1},\qquad V_c=E/fF_0,\qquad
       V_{2c-1}=E/fF_{c-1}.
\end{equation}

\begin{proposition}\label{prop:border}
When $c=s_0$, every nonzero proper right subspace $U\subset V_{c-1}$
satisfies $\dim_D\lin U\ge\dim_D U+1$.
\end{proposition}
\begin{proof}
Let $u=\dim_D U$ and suppose $\dim_D\lin U\le u$. In $E$ put
\[
             P_a=\sum_{|\alpha|\le a}T^\alpha U.
\]
Since $T_z=1$ we can equally use all products of length exactly $a$.
In particular $U\subseteq P_1=\sum_iT_iU$, and $\lin U$ is its image
modulo $fF_0$. By Lemma~\ref{lem:pair} some degree-$c$ product of $U$
is nonzero in $V_{2c-1}$. Equivalently,
\begin{equation}\label{eq:hyperplane}
                         P_c\not\subseteq fF_{c-1}.
\end{equation}

If $P_1=U$, then $U$ is stable under each $T_i$ and hence under $f$.
Invertibility implies $fU=U$. This would give
$P_c=U=fU\subseteq fF_{c-1}$, contrary to \eqref{eq:hyperplane}.
Quotienting by $fF_0$ loses at most one dimension. Thus we must have
\begin{equation}\label{eq:oneedge}
 \dim_D P_1=u+1,\qquad fF_0\subseteq P_1,\qquad \dim_D\lin U=u.
\end{equation}
Choose $p=T_jv\notin U$ with $v\in U$. Then $P_1=U+pD$. For every $i$,
\[
              T_ip=T_jT_iv\in T_jP_1\subseteq P_1+T_jpD.
\]
Commuting $T_i$ past $T_j^b$ gives
$T_iT_j^bp\in T_j^bP_1+T_j^{b+1}pD$. Since $T_jU\subset P_1$,
iteration shows
\begin{equation}\label{eq:slow}
       P_a\subseteq U+\sum_{b=0}^{a-1}T_j^bpD,
       \qquad \dim_D P_a\le u+a.
\end{equation}
Generation of $M$ in degree zero gives
$F_{c-1}=\sum_{|\alpha|\le c-1}T^\alpha F_0$. It follows from
\eqref{eq:oneedge} that $fF_{c-1}\subseteq P_c$. This is a hyperplane,
so \eqref{eq:hyperplane} forces $P_c=E$. By \eqref{eq:slow}, $R\le u+c$.

Finally take $W=(\lin U)^\perp$ in the left section at degree $c-1$.
Equations \eqref{eq:perp} and \eqref{eq:oneedge} give
\[
     0<\dim_D W=R-1-u\le c-1,\qquad
     \dim_D\lin W\le\dim_D U^\perp=R-1-u.
\]
Its complementary degree is $c=e_m$. Lemma~\ref{lem:strict} on the left
requires strict growth, a contradiction.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:C} and~\ref{thm:A}]
Proposition~\ref{prop:border} and its opposite-ring statement give
\eqref{eq:critical} as a lower bound in the missing degree. Together
with \eqref{eq:ranges} this proves the induction for $\SecQ(\be)$ and
part 2 of Theorem~\ref{thm:C}. For the constant-suffix assertion of
Theorem~\ref{thm:A}, absorb any trailing entries of the prefix equal to
$d$ into the suffix. The shortened prefix is still separated and now
strictly smaller than $d$. Apply both parts of Theorem~\ref{thm:C}.
\end{proof}

\section{Further consequences}\label{sec:extensions}
\subsection{Appending a large degree}
\begin{corollary}[Caviglia--De Stefani, {\cite[Theorem~3.6]{CDS}}]\label{cor:append}
Let $n\ge1$ and $2\le d_1\le\cdots\le d_n$.
Suppose $\EGH(d_1,\ldots,d_n)$ holds. Then
$\EGH(d_1,\ldots,d_n,c)$ holds if $c\ge d_n$ and
\begin{equation}\label{eq:append}
                        c\ge\sum_{i=1}^n(d_i-1).
\end{equation}
This can be iterated. For a given full sequence it suffices to know EGH
for every homogeneous ideal containing a fixed Artinian reduction of its
prefix by a regular linear form. The family formulation follows under
the stability hypotheses of Proposition~\ref{prop:slice}.
\end{corollary}
\begin{proof}
Reduce to a full sequence. Use the proof of Section~\ref{sec:induction}
with $D=L$ and no section pencils before adjoining $z$. The only
lower-dimensional input in \eqref{eq:ranges} is the shadow inequality for
$N$, the scalar quotient by the first $n$ forms and the regular linear
form $z$. After eliminating $z$, the restricted forms are regular in
$n$ variables, so the hypothesis supplies this input by
Proposition~\ref{prop:shadow}. The equality argument of
Proposition~\ref{prop:border} needs no further hypothesis on the prefix.
For a fixed reduction, use the given regular form directly over its
ground field, even if finite. Any extension needed for strict growth
tests just the subspace in question, whose dimensions descend. We
never need EGH for all ideals of the base-changed reduction.
\end{proof}

For example, $\EGH(3,4,5,20^{[r]})$ holds for every $r\ge1$ since
$5=(3-1)+(4-1)$. We can then append a degree at least $9+19r$. In this
corollary the use of ordinary EGH is legitimate because the smaller
section is scalar; in Lemma~\ref{lem:layer} this need not be the case.

\subsection{Actual powers of forms of one degree}
The coefficient construction also applies before imposing powers of
the given equations. Here it matters that the equations themselves are
powers, not just that their degrees have a common divisor.

\begin{theorem}\label{thm:actualpowers}
Let $1\le n\le q$, let $g_1,\ldots,g_n\in S_d$ be a homogeneous regular
sequence of common degree $d\ge2$ over $k$, and let
$1\le m_1\le\cdots\le m_n$ be integers. EGH holds for
$g_1^{m_1},\ldots,g_n^{m_n}$ if $n=1$, or under the following conditions
for $n\ge2$:
\begin{enumerate}
\item In characteristic $p>0$, $m_1,\ldots,m_{n-1}$ are powers of $p$
(including $1$); in characteristic zero, $m_1=\cdots=m_{n-1}=1$.
\item $m_{n-1}$ divides $m_n$.
\end{enumerate}
\end{theorem}
\begin{proof}
This family is stable under slicing, as regularity of the restricted
powers implies regularity of the restricted bases. Reduce to $q=n$;
for $n=1$ one can take $Y_1=x_1$ and $g_1$ is a scalar multiple of
$Y_1^d$. For $n\ge2$ apply
Theorem~\ref{thm:B} to the span of the $g_i$. There are invertible linear
coordinates $\lambda_i$ over $L$ such that
\[
                  g_i=\lambda_i(Y_1^d,\ldots,Y_n^d)\quad\text{in }P.
\]
The graded right map
\[
 L[y_1,\ldots,y_n]\otimes_LD\longrightarrow P,\qquad
                      y^\alpha a\longmapsto Y^\alpha a
\]
is bijective. Indeed modulo the $g_i$ the truncated monomials are a basis
by Proposition~\ref{prop:bases}. In degree $t$ subtract a combination of
these representatives; the remainder is $\sum_i g_i w_i$ with $w_i$ in
degree $t-d$. Use induction on degree and the displayed identities for
$g_i$ to lift spanning. The polynomial dimensions agree in each degree.
The map intertwines the $y_j$ with left multiplication by $Y_j$ and
respects central scalars. Applying it to generator multiples on both
sides therefore induces a right-space isomorphism
\begin{equation}\label{eq:lift}
 \frac{L[y]}{(\lambda_i(y_1^d,\ldots,y_n^d)^{m_i}:1\le i\le n)}
       \otimes_LD\ \simeq\ \frac{S}{(g_1^{m_1},\ldots,g_n^{m_n})}\otimes_k D.
\end{equation}

Put $u_i=y_i^d$ and eliminate the rows $\lambda_i$ in order, permuting
columns as needed to choose pivots. For $i<n$ adding earlier rows to row
$i$ changes its $m_i$th power by an element of the preceding power ideal:
in characteristic $p$ use
\[
       \Big(\lambda_i+\sum_{j<i}a_j\lambda_j\Big)^{m_i}
       =\lambda_i^{m_i}+\sum_{j<i}a_j^{m_i}\lambda_j^{m_i},
\]
and $m_i\ge m_j$. In characteristic zero the exponent is one. For the
last row compare first at exponent $m_{n-1}$, then raise the congruence
to the power $m_n/m_{n-1}$. Rescaling pivots by units now gives rows
$u_i+\sum_{j>i}a_{ij}u_j$ without changing the ideal of powers.

The resulting relations are monic with leading monomials $y_i^{dm_i}$.
Reduction decreases lex order in a fixed degree, so the corresponding
box spans. Its cardinality agrees degree by degree with the right dimension
by \eqref{eq:hilbert} and \eqref{eq:lift}, hence this is a basis. Products
outside the box reduce to strictly smaller terms. Apply
Lemma~\ref{lem:pivots} to the inverse image of $U_D$ in \eqref{eq:lift}
and use \eqref{eq:scalar} to obtain \eqref{eq:shadow}.
\end{proof}

The exponent restriction enters the elimination step. For instance, in
characteristic zero set $X=y_1^2$, $Y=y_2^2$, $Z=y_3^2$ and consider the
relations $X+Y+Z,X^2,(X+Z)^2$. After eliminating $X$ the latter two give
$(Y+Z)^2,Y^2$. Their difference has leading monomial $YZ$, outside
$(X,Y^2,Z^2)$. This concerns the fixed elimination order, not a failure
of the Hilbert function conjecture.

\section{Limits of the comparison}\label{sec:limits}
\subsection{The remaining module inequality}
For $\be=(\be',c)$ as in Section~\ref{sec:induction}, suppose only that
$\SecQ(\be')$ is available. The proof of \eqref{eq:ranges} still applies,
so the unaccounted interval before the equality argument is
\[
                              c-1\le t\le s_0-1.
\]
If $c<s_0$ this has $s_0-c+1$ degrees. In \eqref{eq:dehom} the filtration
now stabilizes at $F_{s_0}=E$ by \eqref{eq:M}, and $f$ is still invertible.
We have $V_t=F_t/fF_{t-c}$. For the inverse image $\widetilde U$ of
$U\subseteq V_t$ in $F_t$, dehomogenization gives exactly
\begin{align*}
 \dim_D U&=\dim_D\widetilde U-\dim_D F_{t-c},\\
 \dim_D\lin U&=\dim_D\Big(\sum_i T_i\widetilde U+fF_{t+1-c}\Big)
                               -\dim_D F_{t+1-c}.
\end{align*}
Indeed one must add the target relation space before quotienting and
subtract its full dimension. A comparison on the associated graded
pieces does not by itself control the intersection with that relation
space. For example $\EGH(2,2,2,2)$ does not establish
$\SecQ(2,2,2,2)$: the latter asks also about noncentral sections, with
$c=2$, $s_0=3$ and remaining degrees $1,2$. This is why the conditional
step in Theorem~\ref{thm:C} cannot simply be iterated as a scalar induction.

\subsection{An obstruction to prescribing all powers}
Even when the original equations are simple, it can be impossible to
find nonzero pencils with the individual smaller nilpotence exponents.
In five variables take
\[
                 f_i=x_i(x_i-x_5)\quad(1\le i\le4),\qquad f_5=x_5^3.
\]
The equations form a regular sequence: their only common affine zero
over the algebraic closure is the origin. Their pairwise coprime leading
monomials are the indicated pure powers. Suppose a linear form
$Y=\sum_{i=1}^5 x_i a_i$ over a division ring containing $k$ centrally
satisfies $Y^2=0$ modulo these equations. Only the first four equations
can occur in degree two. Evaluate their polynomial identity for $Y^2$
at $p_\epsilon=(\epsilon_1,\ldots,\epsilon_4,1)$ with
$\epsilon_i\in\{0,1\}$. Then $Y(p_\epsilon)^2=0$, whence
$Y(p_\epsilon)=0$. The zero choice gives $a_5=0$ and the four unit
choices give $a_1=\cdots=a_4=0$. These are points over $k$ itself; no
extension of the center of $D$ is used. This obstructs the proposed
pencils, not EGH.

\subsection{Changing the degrees by multiplication}
There is a simpler scalar argument for a single smaller degree, which
also shows why increasing several degrees can lose information. For a
full sequence let $\bd'=(d'_1,\ldots,d'_n)$ be nondecreasing with
$d'_i\ge d_i$ and suppose $\EGH(\bd')$ holds. Write
$\delta=\sum_i(d'_i-d_i)$, $\Delta_t=H^{\bd'}_t-H^{\bd}_t$ for the
difference of the box dimensions. For $U\subseteq A_t$, $u=\dim_k U$,
\begin{equation}\label{eq:padding}
 \dim_k\lin U\ \ge\ \max\{L_{\bd',t+\delta}(u),
                         L_{\bd',t}(u+\Delta_t)-\Delta_{t+1}\}.
\end{equation}
Over an infinite extension, change one form $f_i$ at a time to $h_if_i$,
where $h_i$ is a power of a regular linear form modulo the other current
forms, or $1$ for an unchanged degree. If $I'$ is their ideal then
$(I',h_if_i):h_i=(I',f_i)$. Multiplication by $\prod_i h_i$ thus
embeds $A(-\delta)$ into the new quotient, giving the first bound.
Under the natural surjection back to $A$, the inverse image of $U$ in
degree $t$ has dimension $u+\Delta_t$. Its shadow maps onto $\lin U$
with kernel of dimension at most $\Delta_{t+1}$, giving the second.

When $\bd=(a,d^{[n-1]})$ and $\bd'=d^{[n]}$, multiplication by
$y_1^{d-a}$ identifies the smaller box layer with the prefix in the larger
layer having first exponent at least $d-a$. It preserves the order and
all surviving increments, so the first bound is exact as a box comparison.
On the other hand, for $\bd=2^{[4]}$, $\bd'=3^{[4]}$, $t=1$, $u=2$,
the required bound is $5$ and the two terms are $3$ and $7-4=3$.

\section{Scope of the verification}\label{sec:checks}
The proofs above are independent of the accompanying computations.

\paragraph{Lean 4.}
The formalization proves Theorems~\ref{thm:A} and~\ref{thm:B},
the implication and the separated-section assertion of
Theorem~\ref{thm:C}, Theorems~\ref{thm:rank} and~\ref{thm:actualpowers},
the append implication of Corollary~\ref{cor:append} and, over an
algebraically closed field, Corollary~\ref{cor:words}. It also proves
\eqref{eq:padding}, the unsorted $(3,2)$ counterexample and the
five-variable obstruction to a nonzero pencil of square zero.
The last formal statement does not include homogeneity or regularity
of the five equations.

The formal proof of rank divisibility uses graded $G_0$ localization
in affine and Rees coordinates. The kernel bundle and smoothness
statements of Proposition~\ref{prop:chart}, the scheme-theoretic
argument and the Chow-group calculation in Section~\ref{sec:rank}
belong to the proof on paper. For Theorem~\ref{thm:C}(2) and
Proposition~\ref{prop:bases}, the left statements follow by the
opposite-ring construction. The single-section hypothesis in
Theorem~\ref{thm:C}(1) is used in the formal layer lemma. The
single-reduction and family variants of Corollary~\ref{cor:append}
are not separate formal theorems.

The formalization does not cover the illustrative examples or the finite
computations.

\paragraph{Finite checks.}
The accompanying \texttt{verify.py} tests the skew sums and cyclic
pencils in degrees two through six, the diagonal orbit count in four
small cases, and the contraction calculation for binary cubics.
It also compares shadows in finite boxes and in sampled complete
intersections over $\QQ,\FF_2,\FF_3,\FF_5,\FF_7$. Exhaustive subspace
enumeration is confined to two ternary cubic systems over $\FF_2$.

For a one-sided test over the rational Hamilton quaternions take
$Y=\mathrm i x_1+\mathrm j x_2+\mathrm k x_4$ and $Z=x_5$.
Then $Y^2=-(x_1^2+x_2^2+x_4^2)$, and with central equations
$x_1^2,x_2^3,x_3^3,Y^4,Z^4$ the section has residual degrees
$(2,3,3)$. The script checks both inclusions in \eqref{eq:incoming}.
In residual degree two, 17 of the 22 nonzero proper layers tested attain
the bound $u+1$ of \eqref{eq:critical}. These tests use exact arithmetic.
They give no general rank or shadow comparison.

\paragraph{Author contributions and use of AI.} Peiwei Wu and Qian Peng conceived the project, designed the research strategy, and supervised the verification and manuscript preparation. Large language models (Antigravity) were used as research assistants for proof exploration, computational verification scripts, Lean 4 formalization, and LaTeX drafting; all mathematical arguments and final claims were reviewed and verified by the authors.


\begin{thebibliography}{CDSS}
\footnotesize\raggedright
\setlength{\itemsep}{3pt}
\bibitem[Ab]{Ab}
A. Abedelfatah, \emph{Quadratic ideals in six variables and the
Eisenbud--Green--Harris conjecture}, preprint, \href{https://arxiv.org/abs/2607.20035}{arXiv:2607.20035},
July 22, 2026.

\bibitem[CDS]{CDS}
G. Caviglia and A. De Stefani, \emph{The Eisenbud--Green--Harris conjecture
for fast-growing degree sequences}, Ann. Sc. Norm. Super. Pisa Cl. Sci.
(5) \textbf{25} (2024), no.~3, 1753--1762,
\href{https://doi.org/10.2422/2036-2145.202203_025}{doi:\texttt{10.2422/2036-2145.202203\_025}}.
Numbering follows \href{https://arxiv.org/abs/2007.15467}{arXiv:2007.15467}, November 18, 2020.

\bibitem[CDSS]{CDSS}
G. Caviglia, A. De Stefani and E. Sbarra, \emph{The Eisenbud--Green--Harris
conjecture}, in \emph{Commutative Algebra}, Springer, Cham, 2021,
159--187, \href{https://doi.org/10.1007/978-3-030-89694-2_5}{doi:\texttt{10.1007/978-3-030-89694-2\_5}}.
Numbering follows \href{https://arxiv.org/abs/2106.14759}{arXiv:2106.14759}, January 17, 2022.

\bibitem[CL]{CL}
G. F. Clements and B. Lindstr\"om, \emph{A generalization of a combinatorial
theorem of Macaulay}, J. Combinatorial Theory \textbf{7} (1969),
no.~3, \href{https://doi.org/10.1016/S0021-9800(69)80016-5}{230--238}.

\bibitem[CM]{CM}
G. Caviglia and D. Maclagan, \emph{Some cases of the Eisenbud--Green--Harris
conjecture}, Math. Res. Lett. \textbf{15} (2008), no.~3,
\href{https://doi.org/10.4310/MRL.2008.v15.n3.a3}{427--433}.
Numbering follows \href{https://arxiv.org/abs/math/0611488}{arXiv:math/0611488}, November 16, 2006.

\bibitem[Chi]{Chi}
B. Chi, \emph{The Eisenbud--Green--Harris and Lex-Plus-Powers conjectures
in arbitrary characteristic}, preliminary working note, December 13, 2026,
\href{https://doi.org/10.5281/zenodo.25142464}{doi:10.5281/zenodo.25142464}.

\bibitem[DC]{DC}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Commuting-Division-Coefficient-Forms-and-the-Artinian-Eisenbud-Green-Harris-Conjecture-September-23-2026/paper.pdf}{\emph{Commuting Division-Coefficient Forms and the Artinian
Eisenbud--Green--Harris Conjecture}}, preprint, September 23, 2026.

\bibitem[EGH93]{EGH93}
D. Eisenbud, M. Green and J. Harris, \emph{Higher Castelnuovo theory},
Ast\'erisque \textbf{218} (1993),
\href{https://www.numdam.org/item/AST_1993__218__187_0/}{187--202}.

\bibitem[EGH96]{EGH96}
D. Eisenbud, M. Green and J. Harris, \emph{Cayley--Bacharach theorems and
conjectures}, Bull. Amer. Math. Soc. (N.S.) \textbf{33} (1996), no.~3,
\href{https://doi.org/10.1090/S0273-0979-96-00666-0}{295--324}.

\bibitem[Fu]{Fulton}
W. Fulton, \emph{Intersection Theory}, second edition, Ergebnisse der
Mathematik und ihrer Grenzgebiete (3), vol.~2, Springer, 1998.

\bibitem[GH]{GH}
S. G\"unt\"urk\"un and M. Hochster, \emph{The Eisenbud--Green--Harris conjecture
for defect two quadratic ideals}, Math. Res. Lett. \textbf{27} (2020), no.~5,
\href{https://doi.org/10.4310/MRL.2020.v27.n5.a4}{1341--1365}.

\bibitem[LPP]{LPP}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-Artinian-Lex-Plus-Powers-Betti-Theorem-September-23-2026/paper.pdf}{\emph{The Artinian Lex-Plus-Powers Betti Theorem}}, preprint,
September 23, 2026.

\bibitem[MP]{MP}
J. Mermin and I. Peeva, \emph{Hilbert functions and lex ideals},
J. Algebra \textbf{313} (2007), no.~2,
\href{https://doi.org/10.1016/j.jalgebra.2007.03.036}{642--656}.

\bibitem[Qu]{Quillen}
D. Quillen, \emph{Higher algebraic $K$-theory I}, in \emph{Algebraic
$K$-Theory I: Higher $K$-Theories}, Lecture Notes in Math. \textbf{341},
Springer, 1973, 85--147.

\bibitem[We]{Weibel}
C. A. Weibel, \emph{The $K$-book: An Introduction to Algebraic $K$-theory},
Graduate Studies in Mathematics \textbf{145}, American Mathematical Society,
2013. \href{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.V.pdf}{Chapter~V}.
\end{thebibliography}
\end{document}